\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\hypersetup{pdftitle={A decagon obstruction to the octagonal centering-gap constant},pdfauthor={Robert Barritz}}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\PaperTitle{A decagon obstruction to the octagonal centering-gap constant}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{5 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For an origin-symmetric planar convex body $K$, let $V(K)$ be its vertex index
and let $W(K)$ restrict the enclosing polygons to origin-centered
quadrilaterals. We examine whether the local coefficient $9/64$ previously obtained for
genuine symmetric octagons extends to all origin-symmetric planar convex
bodies. Conditional on the stated earlier hexagon minimum and equality
classification, and the local estimates from the no-linear-gap analysis
specified below, the answer is negative: we construct a rational decagon
family approaching the affine-regular hexagon $H$ for which
\[
 \liminf_{e\downarrow0}
 \frac{W(K_e)-V(K_e)}{(d_{\rm BM}(K_e,H)-1)^2}
 \ge \frac{110\sqrt2-135}{128}>\frac9{64}.
\]
An added vertex pair separates a relevant gauge change from the old
containment contacts. The proof identifies the actual global centered
minimum, compares it with a feasible noncentral enclosure, and supplies an
explicit linear Banach--Mazur sandwich. It does not determine the exact
unrestricted minimum or the sharp constant for general bodies.
\end{abstract}
\PaperAssuranceStatus{The main result is a provisional candidate theorem,
conditional on the stated earlier candidate results and the specified reused
local arguments. Adversarial AI component and manuscript reviews and exact finite calculations
support parts of the argument; they do not certify the continuous proof or its
imported premises. Further qualified human or appropriate mechanical
verification is needed before it can be treated as established. No qualified
human mathematical examination or formal proof verification is documented.}
\section{The obstruction and its mechanism}\label{sec:introduction}

For an origin-symmetric planar convex body $K$, let $N_K$ be its gauge and put
\[
 c_K(P)=\sum_{p\in\operatorname{vert}P}N_K(p),\qquad
 V(K)=\inf_{P\supset K}c_K(P),\qquad
 W(K)=\inf_{\substack{P\supset K,\ P=-P\\
                         \#\operatorname{vert}P=4}}c_K(P).
\]
The first infimum is over enclosing polygons; the sum counts their distinct
actual extreme vertices. The vertex index $V$ was introduced in~\cite{BL}.
Here $W$ restricts the enclosing polygon to an origin-centered quadrilateral,
so $V\le W$. Both quantities are invariant under invertible linear maps.

Fix
\begin{equation}\label{eq:constants}
 H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\},\qquad
 \rho=\sqrt2,\quad T=1+\rho,\quad B=T/2,\quad C_*=3+2\rho.
\end{equation}
Use the linear, untranslated Banach--Mazur convention
\begin{equation}\label{eq:metric-definition}
 \delta(K)=\inf\{\lambda-1:\lambda\ge1,
        \ H\subset AK\subset\lambda H,\quad
        A\in\operatorname{GL}_2(\mathbb R)\}.
\end{equation}
The recent octagon result~\cite[Theorem 1.1]{intrinsic}, conditional on the
hexagon premises stated below, identifies $9/64$ as the sharp local
coefficient of $(W-V)/\delta^2$ among genuine origin-symmetric octagons.
Under the imports \textup{(H1)}, \textup{(H2)} and \textup{(L)} stated below,
the vertex-count restriction is essential: the displayed decagons have a
larger lower limiting quotient.

For $e>0$ define
\begin{equation}\label{eq:family}
 \begin{split}
 v_e&=(1-e/4,\ 1-2e/3),\\
 w_e&=(-1+e/2,\ 3e/2),\\
 z_e&=(-2/3+7e/24,\ 1/3+25e/24),\\
 K_e&=\operatorname{conv}\{\pm e_1,\pm e_2,
                             \pm v_e,\pm w_e,\pm z_e\}.
 \end{split}
\end{equation}
All assertions involving sufficiently small parameters below mean: there
exists $e_0>0$ such that the assertion holds for every $0<e<e_0$.
No effective value of $e_0$ is asserted.

\paragraph{Conditional imports.}
We use the following named imports, with their status unchanged.
\begin{itemize}
\item[(H1)] $V(H)=W(H)=C_*$, and the minimum among genuine pentagons
enclosing $H$ is $6$~\cite[Theorem 1.1 and Section 5]{hexagon}.
\item[(H2)] Up to a linear symmetry of $H$ and cyclic labels, every
cost-$C_*$ enclosing quadrilateral of $H$ belongs to the family
\begin{equation}\label{eq:hexagon-family}
 \begin{split}
 \overline P(Q,S)&=\left(
 \left(\frac{T}{T-1},\frac{S}{T-1}\right),(0,Q),
 \left(-\frac{T}{T-1},-\frac{Q}{T-1}\right),(0,-S)\right),\\
 Q+S&=T,\qquad Q,S\ge1.
 \end{split}
\end{equation}
The original classification is~\cite[Lemma 3.1]{FirstOrder}; we use it as
restated in \textup{(H2)} of~\cite[Section 1]{nolinear} and in the
conditional-premises paragraph of~\cite[Section 1]{intrinsic}. Its symmetry images
reduce to $R^j\overline P(Q,S)$, $j=0,1,2$, where
$R(x,y)=(x-y,x)$.
\item[(L)] For the fixed old-octagon family~\eqref{eq:old-body}, we accept
the local lower estimates from~\cite[Sections 3--4]{nolinear} in the precise
form~\eqref{eq:old-lower} stated in Section~\ref{subsec:old-lower}, uniformly
over all actual localized quadrilaterals, not only actual minimizers.
\end{itemize}
Only the centered consequences of \textup{(H1)}--\textup{(H2)} are needed here:
$W(H)=C_*$, and its
centered minimizers are the three enclosures
$E_j=R^j\overline P(B,B)$. The stronger source statements above are
sufficient premises, not claims re-proved in this paper. The hexagon value
in (H1) corrects the value $6$ asserted for affine-regular hexagons in the
abstract and Remark 2 of~\cite{BL}; that correction is the subject
of~\cite{hexagon}.

\begin{theorem}\label{thm:main}
Assume \textup{(H1)}, \textup{(H2)} and \textup{(L)}. For all sufficiently small positive
$e$, $K_e$ is a genuine origin-symmetric decagon and $\delta(K_e)>0$.
Moreover
\begin{equation}\label{eq:main-liminf}
 \liminf_{e\downarrow0}
 \frac{W(K_e)-V(K_e)}{\delta(K_e)^2}
 \ge \frac{110\sqrt2-135}{128}
 =0.16065228016437855756\ldots>\frac9{64}.
\end{equation}
\end{theorem}

\paragraph{Mechanism and crux.}
The extra pair $\pm z_e$ separates two geometric data that were linked in
the octagon calculation. The short contact near $-e_1$ remains $w_e$, but
the active gauge at the two other, or \emph{star}, vertices moves to the
new face $[e_2,z_e]$. This increases the quadratic advantage of an
off-center comparison polygon without increasing the leading distortion
of an explicit affine sandwich.

There are two lower-bound obstacles. First, a cheap selected centered
polygon does not determine $W$: every actual centered enclosure in its
neighborhood must be bounded from below. A transverse cusp gives an
exact reset inequality for that purpose. Second, the two other limiting
centered enclosures of $H$ must be excluded. We transfer the earlier
\emph{local lower estimates} from the old octagon, controlling the gauge
loss along arbitrary localizing sequences. After those steps establish
the actual global value of $W$, a same-radial-sum comparison supplies an
upper bound for $V$. The final metric certificate needs only an upper
bound for $\delta$, in the direction required by~\eqref{eq:main-liminf}.

The result does not identify $V(K_e)$ exactly, assert an asymptotic
equality for the actual gap, determine a sharp decagon or all-body
constant, or prove a uniform all-body quadratic upper law. In particular,
it leaves the genuine eight-vertex theorem of~\cite{intrinsic} unchanged.

\section{The decagon and its supporting forms}\label{sec:geometry}

Write $v=v_e$, $w=w_e$, $z=z_e$ when no confusion is possible. The
counterclockwise order is
\[
 e_1,v,e_2,z,w,-e_1,-v,-e_2,-z,-w.
\]
The five distinct consecutive turn determinants are as follows; opposite
vertices give the same five values.
\begin{center}
\begin{tabular}{c|c}
Middle vertex&Turn determinant\\ \hline
$v$&$1-11e/12$\\
$e_2$&$(19e^2-220e+192)/288$\\
$z$&$e(1-e)/12$\\
$w$&$e(4-e)/12$\\
$-e_1$&$e(e+12)/24$
\end{tabular}
\end{center}
They are positive for small positive $e$. The normalized supporting
forms on the five representative edges are
\begin{equation}\label{eq:normals}
\begin{array}{c|c}
\text{Edge}&\text{Form, identified with its coefficient vector}\\ \hline
{}[e_1,v]&n_0=(1,\ (e/4)/(1-2e/3))\\
{}[v,e_2]&n_1=((2e/3)/(1-e/4),\ 1)\\
{}[e_2,z]&n_u=(-(16-25e)/(16-7e),\ 1)\\
{}[z,w]&n_l=((-8+11e)/(8-3e-2e^2),\ (8-5e)/(8-3e-2e^2))\\
{}[w,-e_1]&n_4=(-1,\ 1/3).
\end{array}
\end{equation}
For each row, the form equals $1$ at its two displayed endpoints and
is at most $1$ at every generating point. These statements follow by
substitution; an exact incidence is identically zero, and every other
support margin has positive first nonzero coefficient. Thus the turns
and support tests verify ten genuine vertices, and
\begin{equation}\label{eq:gauge}
 N_{K_e}(x)=\max_{i\in\{0,1,u,l,4\}}|n_i\cdot x|.
\end{equation}
The finite support tests and their sign certificates are supplied with
the two exact checking routes.

Let
\begin{equation}\label{eq:old-body}
 K_e^0=\operatorname{conv}\{\pm e_1,\pm e_2,\pm v,\pm w\}
 \subset K_e.
\end{equation}
The inserted point satisfies
\[
 z=(e_2+2w)/3+e(-1,1)/24.
\]
Its limit is interior to the hexagon edge $[e_2,-e_1]$. It splits the
old $e_2$--$w$ face into two genuine faces, with
\begin{equation}\label{eq:changed-faces}
 n_u=(-1+9e/8+O(e^2),\ 1),\qquad
 n_l=(-1+e+O(e^2),\ 1-e/4+O(e^2)).
\end{equation}
The coefficient $9/8$ will determine the star gauge, although the
unchanged contact $w=(-1+e/2,3e/2)$ still has the old difference
$3/2-1/2=1$. This is the contact--gauge separation used in the proof.

\section{Two feasible contact constructions}\label{sec:constructions}

Put $A=1-e/4$ and $D=1-2e/3$, so $v=(A,D)$. For $Q,S>0$, with
$Z=Q+S$ close to $T$, set
\begin{equation}\label{eq:p-formula}
 p(Q,S)=\frac{\bigl(AS((A-D)Q-1),\ DQ(1+(A-D)S)\bigr)}
                    {AQ+DS-1},
\end{equation}
and list the polygon vertices cyclically as
\begin{equation}\label{eq:P-family}
 P(Q,S)=\bigl(p(Q,S),\ -Qv,\ -p(S,Q),\ Sv\bigr).
\end{equation}
The formula is obtained by intersecting the lines through the adjacent
radial vertices and the actual contacts $-e_1,e_2$. We use just two
branches:
\begin{equation}\label{eq:branches}
 P_c(Z)=P(Z/2,Z/2),\qquad P_a(Z)=P(1,Z-1).
\end{equation}
The first is centered; the second is an unrestricted comparison.

\begin{lemma}\label{lem:feasible}
There is a fixed closed interval $I$ about $T$, contained in $(2,5/2)$,
such that, for all sufficiently small positive $e$ and every $Z\in I$,
both polygons in~\eqref{eq:branches} have four actual vertices and contain
$K_e$. Their actual costs are
\begin{equation}\label{eq:F}
 F_e(Q,S)=Q+S+n_u\cdot p(Q,S)+n_u\cdot p(S,Q),
\end{equation}
with the branch's values of $Q,S$.
\end{lemma}
\begin{proof}
At $e=0$, $p(Q,S)=(-S,Q)/(Z-1)$, and all four polygon turns have positive
limits on each branch. For a directed side, containment is the
nonnegativity of $\det(P_{i+1}-P_i,g-P_i)$ at each generator $g$.
Number sides $0,1,2,3$ in the order~\eqref{eq:P-family}. On both branches
the incidences
\[
 (0,-e_1),\ (1,-e_2),\ (2,e_1),\ (3,e_2)
\]
are exact. On the endpoint branch, $(0,-v)$ and $(1,-v)$ are also exact,
because its radial vertex is $-v$. There are two remaining zero-limit
tests, $(0,w)$ and $(2,-w)$, whose first-order coefficients are
\begin{equation}\label{eq:cap-margins}
 \frac{Z(3-2Q)}{2(Z-1)},\qquad
 \frac{Z(3-2S)}{2(Z-1)}.
\end{equation}
At $Z=T$ these are $1/2,1/2$ on the centered branch and
$(2+\rho)/4,(2-\rho)/4$ on the endpoint branch. Every other side/generator
test has positive limiting slack, including the inserted $\pm z$.
The endpoint coefficient $Z(5-2Z)/(2(Z-1))$ explains the choice $I\subset(2,5/2)$.
This accounts for all $40$ tests: the centered branch has four exact
incidences, two positive first-order margins and $34$ positive limiting
margins; the endpoint branch has six, two and $32$, respectively.

The radial gauges are exactly $Q,S$, because $v\in\partial K_e$.
At the stars the selected upper form is $n_u$. The only competing form
with a coalescing limit is $n_l$. The first coefficients of
$(n_u-n_l)\cdot p(Q,S)$ and $(n_u-n_l)\cdot p(S,Q)$ are
\begin{equation}\label{eq:gauge-margins}
 \frac{2Q-S}{8(Z-1)},\qquad
 \frac{2S-Q}{8(Z-1)}.
\end{equation}
They are positive on both branches near $T$: for centering they equal
$Z/[16(Z-1)]$, and for the endpoint they are
$(3-Z)/[8(Z-1)]$ and $(2Z-3)/[8(Z-1)]$. All other signed forms in
\eqref{eq:gauge} have strict limiting gaps. Equivalently, the limiting
star rays meet $[e_2,z]$ at parameters $Q/Z,S/Z$ measured from $e_2$;
the endpoint parameters $1/T,\rho/T$ are both below $2/3$.

These are uniform statements, not merely tests at $Z=T$. All residuals
are rational analytic in $(e,Z)$ on a compact neighborhood, with
denominators bounded away from zero. Exact incidences vanish identically
in both variables. Each other test either has a positive limit at $T$,
or its constant term vanishes identically in $Z$ and the displayed
first coefficient is positive there. Shrink a fixed interval $I$ first,
then take $e$ small enough to dominate the common uniform remainders.
Finitely many tests give one interval and one eventual cutoff. Thus
the true gauges are those used in~\eqref{eq:F}.
\end{proof}

The kernel is symmetric in $Q,S$. With $h=(16-25e)/(16-7e)$,
$r=A-D$ and $\Pi=QS$, direct combination gives the useful expression
\begin{equation}\label{eq:kernel}
 F_e=Z+
 \frac{Z^2(hA^2+D^2)-Z(hA+D)+(A+D)Zr(D-hA)\Pi}
      {ADZ^2-(A+D)Z+1+r^2\Pi}.
\end{equation}
Here $h$ changes the \emph{gauge} at the stars. It does not replace an
actual containment contact by a fictitious point.

\section{An exact lower bound in the main centered neighborhood}
\label{sec:reset}

The centered polygon $P_c(T)$ approaches $E_2$, whose radial vertices
are $\pm B(1,1)$. This section bounds every actual centered enclosure
near $E_2$, rather than assuming it has the selected contacts.

Write such an enclosure as $(p,q,-p,-q)$, with $q$ near $-B(1,1)$.
Using the two genuine forms through $v$, define
\begin{equation}\label{eq:reset-coordinates}
 Q=-\tfrac12(n_0+n_1)\cdot q,\qquad
 \xi=(n_0-n_1)\cdot q.
\end{equation}
This is a nonsingular coordinate map near $e=0$, and
\begin{equation}\label{eq:radial-cusp}
 N_{K_e}(q)\ge Q+|\xi|/2.
\end{equation}
Moreover $\xi=0$ means exactly $q=-Qv$. This gauge inequality needs no
assumption that only these two forms are active at the actual point.

For $q=(a,b)$, the necessary side-containment inequalities at $-e_1,e_2$
are
\begin{equation}\label{eq:main-wedges}
 bp_x-(a+1)p_y\ge-b,\qquad
 (b+1)p_x-ap_y\ge-a.
\end{equation}
Let $p^*(Q,\xi)$ be their intersection, obtained by replacing both
inequalities by equalities. At $e=0$,
\[
 q=(-Q+\xi/2,-Q-\xi/2),
\]
and $(-1,1)$ is the positive linear combination of the two left-hand
wedge normals with respective weights
\begin{equation}\label{eq:dual-weights}
 \frac{1-\xi}{2Q-1},\qquad \frac{1+\xi}{2Q-1}.
\end{equation}
They are equal only at $\xi=0$. Their positivity on a small product
collar persists for $e>0$, by nonsingularity and continuity of the
contact systems and of $n_u$. Consequently necessary containment gives
\begin{equation}\label{eq:star-lower}
 n_u\cdot p\ge n_u\cdot p^*(Q,\xi).
\end{equation}
The relaxed intersection need not itself be feasible.

Put $J_e(Q,\xi)=2n_u\cdot p^*(Q,\xi)$. At $e=0$, subtracting and adding
the two contact equations gives
\[
 p_x^*+p_y^*=-\xi,\qquad
 (2Q-1)(-p_x^*+p_y^*)+\xi^2=2Q,
\]
and therefore
\begin{equation}\label{eq:Jzero}
 J_0(Q,\xi)=2\frac{2Q-\xi^2}{2Q-1},\qquad
 \partial_\xi J_0(Q,\xi)=-\frac{4\xi}{2Q-1}.
\end{equation}
The transverse derivative vanishes at $\xi=0$ for every nearby $Q$,
not just at $Q=B$. For $e>0$, analyticity gives
$\partial_\xi J_e(Q,0)=O(e)$ uniformly on the radial collar; exact vanishing
is not asserted.

Choose a compact radial collar around $B$ first. Choose an outer
transverse interval on which the last derivative has strict absolute
bound below $1/2$, retaining nonzero denominators and positive dual
weights. Then take $e$ small enough that $|\partial_\xi J_e|\le1/2$
on that outer product collar, and choose an inner neighborhood whose
reset segments stay in it. Combining~\eqref{eq:radial-cusp} and
\eqref{eq:star-lower}, and integrating along such a segment, gives
\begin{equation}\label{eq:exact-reset}
 \begin{split}
 c_{K_e}(P)&\ge 2Q+|\xi|+J_e(Q,\xi)\\
            &\ge 2Q+J_e(Q,0)+|\xi|/2.
 \end{split}
\end{equation}
This evaluates a lower function at the actual polygon's coordinates;
it makes no unproved assertion that its reset is feasible.

By Lemma~\ref{lem:feasible}, the reset values have matching feasible
centered polygons with their true gauges, and
$2Q+J_e(Q,0)=F_e(Q,Q)$. Shrink the fixed radial interval $I$ if needed.
The unperturbed objective has a strict minimum at $T$, so the scalar
minimum over $I$ is eventually interior. It follows that the main
local minimum is exactly
\begin{equation}\label{eq:main-local}
 W_{\rm main}(K_e)=\min_{Z\in I}F_e(Z/2,Z/2).
\end{equation}
The next section is needed to identify this with the global $W$.

\section{Excluding the two competing centered neighborhoods}
\label{sec:global}

\subsection{Centered localization}

For bodies converging to $H$, all have a common Euclidean circumradius
$R_0$. Hence $N_K(x)\ge\|x\|/R_0$, so bounded cost bounds every vertex.
A minimizing sequence of centered enclosures $\operatorname{conv}\{\pm p,
\pm q\}$ therefore has a convergent subsequence. Its limit still
contains the full-dimensional body, so its two vectors are independent
and the limit is a genuine centered quadrilateral. This proves centered
attainment. The same argument, together with multiplicative gauge and
enclosure comparisons, gives continuity of $W$ at $H$.

Thus any sequence of centered minimizers for $K_e$, $e\downarrow0$,
has a subsequence converging to a centered minimizing enclosure of $H$.
By (H1)--(H2), that limit is one of $E_0,E_1,E_2$. No eight-vertex
hypothesis on the body is involved in this centered compactness argument.

\subsection{The old-body local lower estimates and their scope}
\label{subsec:old-lower}

We need lower bounds in the $E_0,E_1$ neighborhoods, not cheap selected
competitors there. The requisite bounds come from the proof of the
no-linear-gap result~\cite[Sections 3 and 4]{nolinear}. For clarity we
state the precise specialization and why it applies to actual polygons.

In that source the generic splitting body is
\[
 \operatorname{conv}\{\pm e_1,\pm e_2,
   \pm(1+\alpha e,1+\beta e),\pm(-1+\gamma e,d e)\},
 \qquad 0<\gamma<d.
\]
For $K_e^0$ the signed substitution is
\begin{equation}\label{eq:signed-substitution}
 \alpha=-1/4,\qquad\beta=-2/3,\qquad\gamma=1/2,\qquad d=3/2.
\end{equation}
It lies strictly within the fixed generic cone. For every actual
quadrilateral enclosing $K_e^0$ in a sufficiently small fixed neighborhood
of $E_j$, $j=0,1$, the imported estimate \textup{(L)} is
\begin{equation}\label{eq:old-lower}
 c_{K_e^0}(P)\ge C_*+H_j e-Ce^2,
 \qquad
 H_0=\frac{5+11\rho}{24},\quad H_1=-\frac{T}{6}.
\end{equation}
The constant may depend on this fixed direction and collar, but not on
the actual polygon inside it.
The needed scope is stated in~\cite[Section 3 preamble and (6), Lemma 3.1,
and the sentence after (20)]{nolinear}: the lower bounds apply to every
localized actual quadrilateral. Section 4.3's wording for actual minimizers
is a weaker summary; minimality is not used in those local lower-bound proofs.

Here are the proof ingredients and their exact roles. In orientation
$0$, necessary wedge inequalities at both star corners allow the
contacts $w,-w$ to be replaced independently by $-e_1,e_1$. Positive
dual coefficients in~\cite[(6)]{nolinear} bound each selected star gauge from below. The
ordinary transverse reset of~\cite[Lemma 3.1 (Section 3.1)]{nolinear}
applies to every actual nearby polygon;
neither supporting sides nor feasibility of a relaxed intersection is
assumed. After reset, with raw radial coordinates $Q,S>0$ and $Z=Q+S$,
the first-coefficient lower function is
\[
 f_0(Q,S)=\frac{Z}{(Z-1)^2}
 \bigl[-\alpha+2\beta+(d-\gamma Q)_++(d-\gamma S)_+\bigr].
\]
Here $x_+=\max(x,0)$. Convexity and symmetry at fixed $Z$ give
\begin{equation}\label{eq:h0}
 h_0(Z)=\frac{Z}{(Z-1)^2}
              [-\alpha+2\beta+(2d-\gamma Z)_+].
\end{equation}
These are~\cite[(18) and (20), Section 4.1]{nolinear}. Independent contact choices are essential
for a lower bound on arbitrary, possibly off-center, polygons.

Orientation $1$ has a short radial plateau. Set $\theta=\gamma/d=1/3$
and use $q=(-Q+\theta y,y)$, and the analogous opposite radial point.
The radial excess is exactly
\[
 N_{K_e^0}(q)-Q
  =\max\{0,-a_e y,b_e(y-dQe)\},\qquad
 a_e=\theta-\frac{\alpha e}{1+\beta e},\quad
 b_e=\frac{1-\theta}{1-\gamma e}.
\]
Its zero-excess interval is $0\le y\le dQe$. The selected smooth star
sum has transverse slope $(2\theta-1)/(Z-1)^2$ at zero displacement.
At $Z=T$, adding the exterior radial-gauge slopes yields $-1/2$ on
the left of the interval and $+1/2$ on the right. Choose outer collars
first, then inner collars: these \emph{full-objective} slopes remain
bounded away from zero and justify clipping any actual radial point
to the plateau before assuming an $O(e)$ transverse displacement.
After both clips, write $y=deu$, $Y=dev'$, where
$0\le u\le Q$, $0\le v'\le S$. The first coefficient is
\[
 \frac{Z(2\alpha-\beta)+(2\gamma-d)(u+v')}{(Z-1)^2},
\]
whose minimum over that box is
\begin{equation}\label{eq:h1}
 h_1(Z)=\frac{Z}{(Z-1)^2}
          [2\alpha-\beta+\min(0,2\gamma-d)].
\end{equation}
These are~\cite[(21) and (22), Section 4.2]{nolinear}; clipping the star
sum alone would not justify them.

The rational branches have uniformly nonzero denominators on the fixed
collars. After clipping, the scaled cap variables range over a bounded
box. The source's uniform expansions therefore give the lower function
$G(Z)+e h_j(Z)-Ce^2$, where
\begin{equation}\label{eq:G}
 G(Z)=Z+\frac{2Z}{Z-1},\qquad
 G(Z)-C_* =\frac{(Z-T)^2}{Z-1}.
\end{equation}
The functions $h_j$ are Lipschitz near $T$. Completing the square in
$Z-T$ absorbs $e(h_j(Z)-h_j(T))$ with an $O(e^2)$ loss, even for
arbitrary radial drift. Substitution~\eqref{eq:signed-substitution}
gives~\eqref{eq:old-lower}. This is precisely the use of
\cite[(11)--(12), Section 3.2]{nolinear}. Thus~\eqref{eq:old-lower} is a reuse of its local proof,
not an inference from its global first-order theorem. In particular,
the polygon need not minimize the old cost.

\subsection{Sequential control of the gauge loss}

The old body's extra form is
$n_{\rm old}=(-(2-3e)/(2-e),1)$. It is a facet form of $K_e^0$ only,
not of $K_e$. Put
$C(x)=\max(|n_0\cdot x|,|n_1\cdot x|,|n_4\cdot x|)$, so
\[
 N_{K_e^0}(x)=\max(C(x),|n_{\rm old}\cdot x|),\qquad
 N_{K_e}(x)=\max(C(x),|n_u\cdot x|,|n_l\cdot x|).
\]
Inclusion and the maximum inequality imply, for either $a=n_u$ or $n_l$,
\begin{equation}\label{eq:gauge-loss}
 0\le N_{K_e^0}(x)-N_{K_e}(x)
       \le |(n_{\rm old}-a)\cdot x|.
\end{equation}
Exact subtraction gives
\begin{equation}\label{eq:normal-differences}
 \begin{split}
 n_{\rm old}-n_l
 &=\frac{2e(1-e)}{8-3e-2e^2}
                  \left(\frac{3e}{2-e},1\right),\\
 n_{\rm old}-n_u
 &=\left(-\frac{4e(1-e)}{(2-e)(16-7e)},0\right).
 \end{split}
\end{equation}
In the $E_1$ neighborhood, the radial vertices approach the $e_1$ axis;
the first identity bounds their gauge loss by
$C(e|x_y|+e^2\|x\|)$. In the $E_0$ neighborhood they approach the
$e_2$ axis; the second identity gives $Ce|x_x|$. Hence each loss is
$o(e)$ along \emph{any bounded localizing sequence}, with no assumed
convergence rate. This is a sequential conclusion, not a uniform
$o(e)$ estimate over a fixed chart.

At the limiting stars of $E_0$ and $E_1$ the active common forms are
$n_0$ and $n_1$, respectively. The representative stars are
$(T/\rho,B/\rho)$ and $(B/\rho,T/\rho)$, with smallest limiting
absolute-form gaps $B/(3\rho)$ and $B/\rho$. These are positive.
The old and new gauges therefore agree exactly at nearby stars for
small $e$; negatives are covered by symmetry. First fix the neighborhoods
and constant in~\eqref{eq:old-lower}; any localizing subsequence eventually
lies inside the appropriate neighborhood. Only then apply the $o(e)$ gauge
loss. Summing four gauge
comparisons and using~\eqref{eq:old-lower}, every actual localizing
sequence in either competing neighborhood satisfies
\begin{equation}\label{eq:transferred-lower}
 c_{K_e}(P)\ge C_*+H_j e+o(e),\qquad j=0,1.
\end{equation}
Every such $P$ encloses $K_e^0$ by~\eqref{eq:old-body}; this is why the
old actual-polygon lower estimates apply.

\subsection{Global selection}

The feasible main construction at $Z=T$ already yields
\begin{equation}\label{eq:main-upper}
 W(K_e)\le F_e(B,B)=C_*+H_2e+O(e^2),\qquad
 H_2=-\frac{32+5\rho}{48}.
\end{equation}
Direct simplification gives
\[
 H_1-H_2=\frac{B(9\rho-10)}8>0,\qquad
 H_0-H_2=B\left(\frac12+\frac{5\rho}8\right)>0.
\]
If centered minimizers outside the main neighborhood existed for
arbitrarily small $e$, localization would give a subsequence approaching
$E_0$ or $E_1$. Its lower bound~\eqref{eq:transferred-lower}, divided
by $e$, contradicts~\eqref{eq:main-upper}. Hence all centered minima
eventually lie in the main neighborhood. Together with
\eqref{eq:main-local}, this proves the actual global identity
\begin{equation}\label{eq:global-W}
 W(K_e)=\min_{Z\in I}F_e(Z/2,Z/2).
\end{equation}
No differentiable path of actual optimizers has been assumed.

\section{The quadratic comparison of separate scalar minima}
\label{sec:scalar}

Set $F_c(Z)=F_e(Z/2,Z/2)$ and $F_a(Z)=F_e(1,Z-1)$. Their product
variables in~\eqref{eq:kernel} are $Z^2/4$ and $Z-1$. Both reduce at
$e=0$ to $G$ in~\eqref{eq:G}, with
\[
 G'(T)=0,\qquad G''(Z)=\frac4{(Z-1)^3},\qquad G''(T)=\rho>0.
\]
After shrinking $I$, rational analyticity gives uniform Taylor
remainders and derivatives; all denominators are separated from zero.
For small $e$, both scalar second derivatives are positive, and their
first derivatives have opposite signs at the endpoints of $I$.
Each has a unique interior minimizer, denoted $Z_c,Z_a$. Since
$F_i'=G'+O(e)$ and $G''$ has a positive lower bound,
\begin{equation}\label{eq:shrinking-collar}
 |Z_c-T|+|Z_a-T|\le Ce.
\end{equation}

The constant and linear terms of $F_c-F_a$ vanish identically for all
$Z\in I$. Indeed $r=A-D=5e/12$ and $D-hA=17e/24+O(e^2)$ in
\eqref{eq:kernel}, so $\partial_\Pi F_e=O(e^2)$ uniformly on the fixed collar.
Their common first coefficient is
\[
 f_1(Z)=-\frac{Z(27Z-49)}{24(Z-1)^2},\qquad f_1(T)=H_2.
\]
Expanding the rational expression~\eqref{eq:kernel} at second order gives
\begin{equation}\label{eq:kernel-difference}
 F_c(Z)-F_a(Z)=e^2g(Z)+O(e^3),\qquad
 g(Z)=\frac{5Z(Z-2)^2(17Z-27)}{576(Z-1)^3}.
\end{equation}
One can see the source of this expression by writing $u=5/12$ for
the difference of the two coordinates of $v$ to first order and
$E'=9/8$ for the effective star-gauge height. Then
\[
 g(Z)=\frac{2Zu\,[E'(Z-1)-Zu]}{(Z-1)^3}
                       \left(\frac{Z^2}{4}-Z+1\right).
\]
The last factor is the width between the two products at the same
radial sum. In particular
\begin{equation}\label{eq:Gamma}
 \Gamma=g(T)=\frac{u((2-\rho)E'-u)}{4\rho}
            =\frac{110\rho-135}{1152}>0.
\end{equation}
On the shrinking collar~\eqref{eq:shrinking-collar},
$g(Z)=\Gamma+O(e)$, so the difference is
$\Gamma e^2+O(e^3)$ uniformly at both minimizers.

For completeness the exact two-minimizer comparison, with
$m_c=F_c(Z_c)$ and $m_a=F_a(Z_a)$, is
\begin{equation}\label{eq:minimum-comparison}
 (F_c-F_a)(Z_c)\le m_c-m_a\le(F_c-F_a)(Z_a).
\end{equation}
It follows that $m_c-m_a=\Gamma e^2+O(e^3)$; a common minimizer is
neither used nor claimed. Lemma~\ref{lem:feasible} gives the actual
unrestricted upper bound $V(K_e)\le m_a$, whereas
\eqref{eq:global-W} gives the actual centered equality $W(K_e)=m_c$.
Consequently
\begin{equation}\label{eq:gap-lower}
 W(K_e)-V(K_e)\ge\Gamma e^2-Ce^3.
\end{equation}
This is the one-sided information needed below. The calculation of
$m_a$ is not a proof that $m_a$ is the actual unrestricted minimum.

\section{An affine sandwich and the intrinsic quotient}\label{sec:metric}

Consider the invertible map
\begin{equation}\label{eq:M}
 M_e=\begin{pmatrix}1+e/3&0\\ e&1\end{pmatrix}.
\end{equation}
Its inverse images of the representative vertices of $H$ are
\[
 M_e^{-1}e_1=\left(\frac3{3+e},-\frac{3e}{3+e}\right),\quad
 M_e^{-1}e_2=e_2,\quad
 M_e^{-1}(1,1)=\left(\frac3{3+e},\frac{3-2e}{3+e}\right).
\]
The first is $(1-t)e_1+t(-w)$, with $t=2/(3+e)\in(0,1)$, so it is
on the short edge. The second is already a body vertex. At the third
point the only zero-limit upper facet margins are
\[
 1-n_0\cdot M_e^{-1}(1,1)=\frac{e}{4(3+e)},\qquad
 1-n_1\cdot M_e^{-1}(1,1)
       =\frac{e(4-3e)}{(4-e)(3+e)}.
\]
Both are positive. The $n_u,n_l$ tests have positive limiting slack,
and the $n_4$ value is exactly $-2/3$; the opposite tests follow as
well. By symmetry and convexity, $H\subset M_eK_e$.

The outer strips of $H$ are $|x|\le1$, $|y|\le1$, $|x-y|\le1$.
For small positive $e$ their maxima at the five mapped representative
vertices are
\begin{equation}\label{eq:outer-tests}
\begin{array}{c|c|c}
\text{Point}&\text{Maximizing strip}&N_H(M_e\text{point})\\ \hline
e_1&x&1+e/3\\
e_2&y\ \text{or}\ y-x&1\\
v&y&1+e/3-e^2/4\\
w&y-x&1+e/3+e^2/3\\
z&y-x&1+11e/36+7e^2/36.
\end{array}
\end{equation}
The last row is smaller than the $w$ row for small positive $e$;
the other rows are also no larger. Hence
\begin{equation}\label{eq:sandwich}
 H\subset M_eK_e\subset(1+e/3+e^2/3)H,\qquad
 \delta(K_e)\le e/3+e^2/3.
\end{equation}

Also $\delta(K_e)>0$. Indeed, if the infimum in
\eqref{eq:metric-definition} were zero for a fixed full-dimensional
body, sandwich maps with factors decreasing to $1$ would have bounded
operator norms and bounded inverse norms. A subsequence would converge
to an invertible map taking that body exactly to $H$. A genuine decagon
cannot be linearly equivalent to a hexagon. Applying this to $K_e$
proves the strict inequality.

Finally the numerator lower bound~\eqref{eq:gap-lower} is positive for
small $e$. Dividing it by the \emph{upper} bound on the squared distance
in~\eqref{eq:sandwich} yields
\[
 \frac{W(K_e)-V(K_e)}{\delta(K_e)^2}
 \ge\frac{\Gamma-Ce}{(1/3+e/3)^2}.
\]
Taking the lower limit gives $9\Gamma=(110\rho-135)/128$.
Its difference from $9/64$ is $(110\rho-153)/128>0$, since
$2\cdot110^2>153^2$. This proves Theorem~\ref{thm:main}.

The obstruction is already visible with ten vertices: an inserted
long-edge pair can alter the active star gauge without imposing the
octagon's corresponding short-contact restriction. A matching lower
asymptotic for $\delta$ is unnecessary for this counterexample, just
as an exact unrestricted minimum is unnecessary. The sharp coefficient
beyond octagons and a general local upper law remain unresolved here.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\paragraph{Scope and further directions.}
Conditional on (H1), (H2) and (L), the conclusion is a one-sided lower bound
along the displayed genuine decagon family. Under those premises it rules out
extending the octagonal constant $9/64$ to all
origin-symmetric planar convex bodies. It does not change the octagon result,
identify an exact asymptotic for the actual unrestricted minimum, determine the
sharp decagon or general-body coefficient, prove a uniform quadratic upper
bound for general bodies, or give an effective parameter cutoff. These are
separate questions. The extra face changes the active gauge while preserving
useful enclosure contacts; further refinements of that separation may help
formulate a broader local theory.

\paragraph{Research standard, status and verification.}
The author uses the AI Assisted Mathematical Research Public Release Standard
(AIM-R), the author's own published research and verification protocol,
version~2.6, editorial edition~2~\cite{AIMR}, with its organization and readability
companion~\cite{Readability}. The principal result retains provisional candidate
status conditional on (H1), (H2) and (L): the stated hexagon premises and the
precisely identified local lower estimates. The written proof supplies the continuous reductions,
localization and limiting comparison. Exact finite calculations check specified
identities, eventual signs and containment predicates; they do not mechanically
prove those continuous arguments or re-certify the dependencies. The
accompanying Public Research Assurance Record gives the claim-to-evidence map.
This protocol is not external accreditation or certification.

\paragraph{AI assistance and actual human assessment.}
OpenAI Codex assisted substantively with the investigation, proof development,
checking and exposition. ChatGPT (OpenAI) provided adversarial AI component
review of the precursor proof note; the report records its actual context,
examined inputs, findings and corrections. Claude (Anthropic) provided
adversarial AI review of the complete manuscript and a separate fresh-context
exposition assessment; the required citation, hypothesis and record repairs
are incorporated in this successor. Robert Barritz directed the work,
commissioned checks and review, and retains release and correction
responsibility. No qualified human mathematical examination is documented.
AI assessment is not evidence of human mathematical understanding.

\paragraph{Tools and computational resources.}
Python with SymPy, rational arithmetic and exact expressions in
$\mathbb Q(\sqrt2)$ checks named finite algebraic and geometric statements.
Separately written AI reviewer programs check overlapping portions of the
argument, with their actual context and software recorded in the report.
Floating-point nonlinear optimization was exploratory and supplies no
certified minimum or parameter cutoff. The finite replay requires local
Python packages, but no solver, accelerator, network connection or external AI
service. Detailed versions and execution records belong to the companion
report and support.

\paragraph{Reproducibility and supporting material.}
The article, sources and verification report are accompanied by
\begin{quote}\footnotesize
\nolinkurl{PLANAR_DECAGON_COUNTEREXAMPLE_SUPPORT_V1_20261105.zip}\\
\nolinkurl{report/PLANAR_DECAGON_COUNTEREXAMPLE_VERIFICATION_REPORT_V1_20261105.pdf}.
\end{quote}
The support's \texttt{README.md} and \texttt{verify\_support.py} distinguish
byte integrity, exact finite replay and historical exploration. The actual
dependency articles and source passages, checkers, results, component review
and assurance record are included. Frozen precursor notes remain historical;
the present article incorporates the corrected definitions and dual weights.
Hashes establish file identity, rather than mathematical correctness.

\paragraph{Reuse and declarations.}
Original text, code and data are offered under CC0~1.0 Universal. Included
dependency materials, cited works and software retain their applicable rights.

\paragraph{Corrections.}
Reports may be submitted at \url{https://tally.so/r/XxVr7O}, identifying the
edition and affected statement. Robert Barritz retains correction
responsibility. Released editions will be preserved, with substantive
corrections linked to the versions they affect under the response process
recorded in the support.


\begin{thebibliography}{7}
\small\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\bibitem{BL}
K.~Bezdek and A.~E. Litvak, On the vertex index of convex bodies,
\emph{Advances in Mathematics} \textbf{215} (2007), no.~2, 626--641.
\href{https://doi.org/10.1016/j.aim.2007.04.016}{doi:10.1016/j.aim.2007.04.016}.
Public text: \href{https://arxiv.org/abs/1110.4334v1}{arXiv:1110.4334v1}.
\bibitem{hexagon}
R.~Barritz, \emph{The vertex index of the affine-regular hexagon},
Version~1, 28 October 2026.
\href{https://doi.org/10.5281/zenodo.23733326}{doi:10.5281/zenodo.23733326}.
\bibitem{nolinear}
R.~Barritz, \emph{No linear centering gap for octagons near an affine-regular hexagon},
Version~1, paper edition 2 November 2026; repository publication 3 November 2026.
\href{https://doi.org/10.5281/zenodo.23924824}{doi:10.5281/zenodo.23924824}.
\bibitem{intrinsic}
R.~Barritz, \emph{The sharp intrinsic quadratic centering gap for symmetric octagons},
Version~1, 4 November 2026.
\href{https://doi.org/10.5281/zenodo.23959809}{doi:10.5281/zenodo.23959809}.
\bibitem{FirstOrder}
R.~Barritz, \emph{Symmetric octagons with vertex index above the hexagonal value},
Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23847073}{doi:10.5281/zenodo.23847073}.
\bibitem{AIMR}
R.~Barritz, \emph{AI Assisted Mathematical Research Public Release Standard
(AIM-R)}, version~2.6, editorial edition~2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{Readability}
R.~Barritz, \emph{Organization and readability of mathematical papers prepared with AI},
Version~1, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844043}{doi:10.5281/zenodo.23844043}.
\end{thebibliography}
\end{document}